\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting homomorphisms modulo 2 and 3 into templates with a conservative Mal'tsev polymorphism in rank logic over the two-element field},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Hom}{\mathrm{hom}}
\newcommand{\CSP}{\mathrm{CSP}}
\newcommand{\FPR}{\mathrm{FPR}}
\newcommand{\Sol}{\mathrm{Sol}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\rk}{\mathrm{rk}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\mm}{m}
\newcommand{\OddMax}{\mathrm{OddMax}}

\title{Counting homomorphisms modulo 2 and 3 into templates with a conservative Mal'tsev polymorphism in rank logic over the two-element field}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $H$ be a finite relational structure with relations of positive arity and a conservative Mal'tsev polymorphism. We prove that for $p\in\{2,3\}$ the residue modulo $p$ of the number of homomorphisms from a finite structure $G$ to $H$ is definable in fixed-point logic with counting and rank operators over the two-element field. This includes structures $H$ that are not strongly balanced, for which the exact number is, by a theorem stated by Peng and Wu, not definable in rank logic. The proof first shows that pair consistency followed by one system of linear equations over the two-element field decides the constraint satisfaction problem of $H$; a closely related statement for a larger system was stated earlier by Gkantzounis. It then gives a product formula for the number of solutions whose sums of unbounded length range over affine spaces, each factor depending on one affine bit of the summation variable.
\end{abstract}

\noindent{\small\emph{This note is a preprint. Its results may later be combined into a longer paper on counting homomorphisms modulo a prime.}}

\section{Introduction}

A \emph{template} is a finite relational structure $H$ with universe $D$ and finitely many relations, each of arity at least $1$. For a finite structure $G$ of the same signature, $\Hom(G,H)$ is the number of homomorphisms from $G$ to $H$, and $\CSP(H)$ is the class of all $G$ with $\Hom(G,H)>0$. A ternary operation $m$ on $D$ is a \emph{polymorphism} of $H$ if every relation of $H$ is closed under $m$ applied coordinatewise; it is \emph{Mal'tsev} if $m(x,x,y)=m(y,x,x)=y$ for all $x,y$, and \emph{conservative} if $m(x,y,z)\in\{x,y,z\}$ for all $x,y,z$. $\FPR_2$ is fixed-point logic with counting extended by rank operators over the field $\F_2$~\cite{DGHL09}; every class definable in it is decidable in polynomial time.

\paragraph{Earlier work.} Carbonnel gave a polynomial-time algorithm, uniform in the template, for templates with a conservative Mal'tsev polymorphism~\cite{Car16}. Bodirsky and Moorhead (2025) proved that $\CSP(H)$ of every such template is expressible in symmetric linear Datalog extended by tests for the solvability of linear systems over $\F_2$, and state that it is therefore expressible in fixed-point logic with a rank operator over $\F_2$~\cite[Introduction, Theorems~87 and~116]{BM25}. Gkantzounis (November 2026) stated that every such template is solved by one linear system over $\F_2$, the full saturated second level of the affine relaxation on the label-cover encoding of the instance~\cite[Theorem~Z.4, Corollary~Z.7]{Gka26}. Wu and Peng (December 2026) stated that for these templates a stable family of their cohomological consistency test, at the width of the largest arity, yields a solution~\cite[Lemma on the conservative Mal'tsev terminal case]{WP26}; Peng and Wu that a pinned consistency test over the prime fields $\F_p$, $p\le\max(2,n)$ with $n$ the size of the core, decides every template with a weak near-unanimity polymorphism~\cite[Theorem~1.1]{PW26a}; and Zhuk (December 2026) that arc consistency with a linear system over $\F_2$, applied after fixing the value of one variable at a time, solves every template that contains all unary relations and has a weak near-unanimity polymorphism~\cite[Theorem~1.5]{Zhu26}.

For counting modulo a prime $p$, Bulatov and Kazeminia (2025) classified the complexity for $p$-conservative structures except in the case $p>2$ where a closure of the structure has a Mal'tsev polymorphism~\cite[Theorem~1.2 and Section~5]{BK25}. Zheng (October 2026) stated that for $p\in\{3,5\}$ and every template with a conservative Mal'tsev polymorphism, the number of homomorphisms modulo $p$, with unary weights, is computable in polynomial time~\cite[Theorem~2]{Zhe26}. Peng and Wu (December 2026) stated that every bit of $\Hom(G,H)$ is definable in rank logic over a set $\Omega$ of prime fields if and only if $H$ is strongly balanced and a set of primes determined by $H$ is contained in $\Omega$~\cite[Theorem~1]{PW26b}; strong balance is the condition of Dyer and Richerby, who proved that the exact count is \#P-complete for every other template~\cite[Theorem~28]{DR13}. The texts \cite{Gka26,WP26,PW26a,PW26b,Zhe26} are preprints deposited in public repositories; we cite what they state.

\paragraph{Results.} The main result is the following.

\begin{theorem}\label{thm:main}
Let $H$ be a template with a conservative Mal'tsev polymorphism and let $p\in\{2,3\}$. For every $r\in\{0,\dots,p-1\}$ there is a sentence $\psi_r$ of $\FPR_2$ such that for every finite structure $G$ of the signature of $H$,
\[
G\models\psi_r\quad\Longleftrightarrow\quad \Hom(G,H)\equiv r \pmod p .
\]
\end{theorem}

The proof uses the following test, defined in full in Definition~\ref{def:test}. Step~1 (pair consistency) computes a list $L_v\subseteq D$ for every element $v$ of $G$ and a relation $P_{uv}\subseteq D\times D$ for every pair of distinct elements, by removing values and pairs that have no support in a constraint, in another pair, or through a third element. Step~2 asks whether one system of linear equations over $\F_2$ is solvable; its unknowns are indexed by the surviving values, the surviving pairs and the surviving tuples of the constraints.

\begin{theorem}\label{thm:dec}
For every template $H$ with a conservative Mal'tsev polymorphism, a finite structure $G$ of the signature of $H$ has a homomorphism to $H$ if and only if $G$ passes the test of Definition~\ref{def:test}. Consequently $\CSP(H)$ is definable in $\FPR_2$.
\end{theorem}

The second sentence of Theorem~\ref{thm:dec} is the statement of Bodirsky and Moorhead quoted above. The first sentence is a variant of the statement of Gkantzounis: his system has unknowns for all pairs of entries of the label-cover encoding, including pairs of constraint tuples, and needs no consistency step; the system here has unknowns for pairs of values of two elements only and is written after Step~1. We do not know a short derivation of either statement from the other. The proof given here works with the congruences of the lists $L_v$ and uses no reduction between templates.

The third result is the counting formula behind Theorem~\ref{thm:main}; it is stated as Theorem~\ref{thm:count}. For a nonempty relation $R$ closed under a conservative minority operation it expresses $|R|$, as an integer, by products over classes of coordinates, sums over at most $|D|$ terms, and sums $\sum_{w\in W}\prod_P N_P(f_P(w))$ in which $W$ is an affine space over $\F_2$ and the product runs over finitely many indices $P$, each with an affine function $f_P\colon W\to\F_2$ and a function $N_P$ of one bit. Modulo $2$ and modulo $3$ such a sum is determined by ranks over $\F_2$, because a nonzero residue modulo $3$ is $\pm1$.

\begin{example}\label{ex:unbalanced}
Let $D=\{c_0,c_1,d\}$, let $q(c_0)=q(c_1)=0$ and $q(d)=1$, and let $H$ have the relation $Q=\{z\in D^4: q(z_1)+q(z_2)+q(z_3)+q(z_4)\ \text{is even}\}$; this is one of the relations $Q_C$ of~\cite{Zhe26}. The operation that returns the value occurring once on a triple with a repeated value (and the common value on a constant triple) and returns $d$ on triples of pairwise distinct values is a conservative Mal'tsev operation $m$ with $q(m(x,y,z))=q(x)+q(y)+q(z)$ modulo $2$, so it is a polymorphism of $H$. The matrix with rows and columns indexed by $D$ and entry $\#\{(z_3,z_4):(x,y,z_3,z_4)\in Q\}$ at $(x,y)$ has the rows $(5,5,4)$, $(5,5,4)$ and $(4,4,5)$; all entries are positive and the rank is $2$. In the sense of~\cite{PW26b}, following~\cite{DR13}, $H$ is \emph{strongly balanced} if for every relation $R(\bar x,\bar y,\bar z)$ primitive-positive definable in $H$, with disjoint blocks of variables $\bar x,\bar y,\bar z$, the matrix with entry $\#\{\bar z:R(\bar x,\bar y,\bar z)\}$ at $(\bar x,\bar y)$ has rank one on each connected component of its support; the relation $Q$ with blocks $z_1$, $z_2$, $(z_3,z_4)$ shows that $H$ is not strongly balanced. Theorem~\ref{thm:main} applies to $H$.
\end{example}

\paragraph{Scope.} Theorems~\ref{thm:main} and~\ref{thm:dec} hold for every finite universe $D$, every finite signature of relation symbols of arity at least $1$, every template with a conservative Mal'tsev polymorphism, and every finite structure $G$. Theorem~\ref{thm:main} is proved for the moduli $2$ and $3$ only; it gives no definability statement for a modulus $p\ge5$, and it does not make the number $\Hom(G,H)$ itself definable. The hypothesis is on the polymorphisms of $H$; nothing is claimed for the $p$-conservative structures of~\cite{BK25}, whose hypothesis is on a closure of $H$. Theorem~\ref{thm:dec} is a statement about the test of Definition~\ref{def:test} and does not show that Step~1 or the pair unknowns are needed.

\paragraph{Idea of the proofs.} The clone generated by a conservative Mal'tsev operation contains a conservative minority operation $\mm$ (Carbonnel), and under $\mm$ every subset $M$ of $D$ with at least two elements has a unique maximal congruence (Bodirsky and Moorhead). We call $M$ \emph{binary} if this congruence has two classes and \emph{big} if it has at least three. (Linked elements, sections and label vectors are defined in Sections~\ref{sec:families} and~\ref{sec:count}.) For Theorem~\ref{thm:dec}, a solution of the linear system is turned into a homomorphism in two ways. At binary lists it selects the class of odd weight, and terms of $\mm$ that compute the largest value of odd multiplicity on chains produce, in every constraint, a tuple in the selected classes. At big lists, commutator theory shows that every set of constraint tuples left by Step~1 is the direct product of its projections to the components (classes of linked elements) and to the remaining positions, so a child of odd weight can be selected independently in each component. For Theorem~\ref{thm:main}, the same product decomposition handles big lists, and for binary lists we prove that after fixing all class labels the solution set is a direct product of factors each depending on one bit of the label vector. The label vectors of the solutions are exactly the images of the solutions of the linear system written with the exact lists and pairs, so modulo $2$ the sum over label vectors counts the points of an affine space, and modulo $3$, where every nonzero term is $\pm1$, it is a signed count over an affine space; both are given by ranks.

\paragraph{Credit and priority.} The minority term is Carbonnel's~\cite{Car16}, in the form~\cite[Lemma~11]{BM25}; the unique maximal congruence is~\cite[Corollary~18]{BM25}. Selecting a child of odd weight also occurs in~\cite[Lemma~Z.2]{Gka26} and~\cite{WP26}, on a different tree. For lists that are simple algebras, Lemma~\ref{lem:fact} is a case of the Rectangularity Theorem of Barto and Kozik in the form of Bergman and DeMeo~\cite[Corollary~5.6]{BD22}, which~\cite[proof of Theorem~3]{WP26} applies in the same way. For two-element lists, the inclusion of the labels of the $\F_2$-solutions in the labels of the solutions in Lemma~\ref{lem:lab} is checked inside the proof of the terminal lemma of~\cite{WP26}. For Theorem~\ref{thm:main}, computability in polynomial time at $p=3$ was stated in~\cite[Theorem~2]{Zhe26} (25 October 2026), whose Lemma~9 is stated to evaluate sums of the above kind modulo $3$ and $5$ and whose Lemmas~5--8 are stated to reduce the count to them. For strongly balanced $H$ the statement is contained in what~\cite[Theorem~1]{PW26b} (8 December 2026) states, whose Lemma~3.1 is a product decomposition of the same kind: the set $S(H^+)$ of primes in that theorem ($H^+$ is $H$ with all singleton unary relations) is contained in $\{2\}$, because the conservative minority $\mm$ is a polymorphism of $H^+$ and the minority identities have no solution $ax+by+cz$ in the affine clone over $\F_p$ for an odd prime $p$. To our knowledge, definability in $\FPR_2$ of the residues modulo $2$ and $3$ of $\Hom(\cdot,H)$ for templates with a conservative Mal'tsev polymorphism that are not strongly balanced has not been stated before. For affine templates on two elements the statement is in our earlier note~\cite{W26}, which treats every prime modulus for affine templates on two and three elements.

\section{Preliminaries}\label{sec:prelim}

Structures are finite with nonempty universe. Throughout, $H$ is a template with universe $D$ and a conservative Mal'tsev polymorphism.

\paragraph{Instances.} An \emph{instance} is a nonempty finite set $V$ of \emph{variables} with a finite list of \emph{constraints}; a constraint $C$ has a scope $(v_1,\dots,v_k)\in V^k$, repetitions allowed, and a relation $R_C\subseteq D^k$, $k\ge1$. A \emph{solution} is a map $h\colon V\to D$ with $(h(v_1),\dots,h(v_k))\in R_C$ for every constraint. A structure $G$ of the signature of $H$ is the instance with $V$ the universe of $G$ and one constraint with relation $R^H$ for every symbol $R$ and every tuple of $R^G$; its solutions are the homomorphisms from $G$ to $H$. We also use instances whose relations are not relations of $H$; what matters is the operation under which they are closed.

\begin{definition}[The test]\label{def:test}
\emph{Step 1.} Keep a list $L_v\subseteq D$ for every variable $v$ and a relation $P_{uv}\subseteq D\times D$ for every ordered pair of distinct variables, with $P_{vu}=\{(b,a):(a,b)\in P_{uv}\}$ at all times. For a constraint $C$ with scope $(v_1,\dots,v_k)$ let $T_C$ be the set of all $t\in R_C$ with $t_i=t_j$ whenever $v_i=v_j$, $t_i\in L_{v_i}$ for every $i$, and $(t_i,t_j)\in P_{v_iv_j}$ whenever $v_i\ne v_j$. Start with $L_v=D$ and $P_{uv}=D\times D$ and apply the following removals until none applies:
\begin{enumerate}[(a)]
\item remove $a$ from $L_v$ if for some constraint $C$ and position $i$ with $v_i=v$ no $t\in T_C$ has $t_i=a$;
\item remove $a$ from $L_u$ if for some $v\ne u$ no $b$ has $(a,b)\in P_{uv}$;
\item remove $(a,b)$ from $P_{uv}$ and $(b,a)$ from $P_{vu}$ if (i)~$a\notin L_u$ or $b\notin L_v$; or (ii)~for some constraint $C$ and positions $i,j$ with $(v_i,v_j)=(u,v)$ no $t\in T_C$ has $(t_i,t_j)=(a,b)$; or (iii)~for some variable $w\notin\{u,v\}$ no $c$ has $(a,c)\in P_{uw}$ and $(c,b)\in P_{wv}$.
\end{enumerate}
The instance \emph{passes Step 1} if at the end every $L_v$, every $P_{uv}$ and every $T_C$ is nonempty.

\emph{Step 2.} With the final lists, pairs and sets $T_C$, take unknowns over $\F_2$: $X_{v,a}$ for every variable $v$ and $a\in L_v$; $Z_{uv,ab}$ for every pair of distinct variables and $(a,b)\in P_{uv}$, where $Z_{vu,ba}$ and $Z_{uv,ab}$ are the same unknown; $Y_{C,t}$ for every constraint $C$ and $t\in T_C$. The equations are
\begin{align*}
&\textstyle\sum_{a\in L_v}X_{v,a}=1 &&\text{for every } v;\\
&\textstyle\sum_{b:(a,b)\in P_{uv}}Z_{uv,ab}=X_{u,a} &&\text{for all distinct } u,v \text{ and } a\in L_u;\\
&\textstyle\sum_{t\in T_C}Y_{C,t}=1 &&\text{for every } C;\\
&\textstyle\sum_{t\in T_C:\,t_i=a}Y_{C,t}=X_{v_i,a} &&\text{for every } C,\ i \text{ and } a\in L_{v_i};\\
&\textstyle\sum_{t\in T_C:\,(t_i,t_j)=(a,b)}Y_{C,t}=Z_{v_iv_j,ab} &&\text{for every } C,\ i,j \text{ with } v_i\ne v_j,\ (a,b)\in P_{v_iv_j}.
\end{align*}
The instance \emph{passes the test} if it passes Step 1 and this system has a solution.
\end{definition}

A \emph{family} $F=(L,P)$ for an instance consists of lists $L_v\subseteq D$ and relations $P_{uv}\subseteq L_u\times L_v$ for distinct $u,v$ with $P_{vu}$ the transpose of $P_{uv}$; it determines the sets $T_C=T_C(F)$ as in Step~1. $F$ is \emph{stable} if no removal (a), (b), (c) applies to it, and \emph{nonempty} if every $L_v$, $P_{uv}$ and $T_C(F)$ is nonempty. An \emph{$\F_2$-solution} of $F$ is a solution of the system of Step~2 written with the lists, pairs and tuple sets of $F$. For a stable family and a constraint $C$,
\begin{equation}\label{eq:S}
\pr_iT_C=L_{v_i},\qquad \pr_{ij}T_C=P_{v_iv_j}\ \ (v_i\ne v_j),
\end{equation}
every $a\in L_u$ has a $b$ with $(a,b)\in P_{uv}$, and every $(a,b)\in P_{uv}$ has, for every $w\notin\{u,v\}$, a $c$ with $(a,c)\in P_{uw}$ and $(c,b)\in P_{wv}$.

\paragraph{The minority operation and the tree of a list.} By Carbonnel's lemma~\cite{Car16} in the form~\cite[Lemma~11]{BM25}, the clone generated by a conservative Mal'tsev operation on a finite set contains a conservative minority operation, that is, a conservative operation $\mm$ with $\mm(x,x,y)=\mm(x,y,x)=\mm(y,x,x)=y$. We fix such an $\mm$ in the clone of the given polymorphism of $H$; it is a polymorphism of $H$. A set is \emph{closed} if it is closed under $\mm$ applied coordinatewise. Every subset of $D$ is closed. All algebras below are subalgebras of finite powers of $(D;\mm)$ and their quotients; congruences are congruences with respect to $\mm$. Since $\mm$ is a Mal'tsev operation, congruences of these algebras permute and the variety generated by $(D;\mm)$ is congruence modular.

\begin{theorem}[{Bodirsky and Moorhead~\cite[Corollary~18]{BM25}}]\label{thm:coatom}
If $M\subseteq D$ has at least two elements, the algebra $(M;\mm)$ has a unique maximal proper congruence.
\end{theorem}

We write $\eta_M$ for this congruence and call its classes the \emph{children} of $M$. Every proper congruence of $M$ is contained in $\eta_M$. $M$ is \emph{big} if it has at least three children, \emph{binary} if it has exactly two, and a \emph{leaf} if $|M|=1$. We use three facts from commutator theory in congruence modular varieties, in the form of Freese and McKenzie~\cite{FM87}: the commutator of congruences satisfies $[\theta,\psi]\le\theta\wedge\psi$ and $[\theta,\psi\vee\gamma]=[\theta,\psi]\vee[\theta,\gamma]$ \cite[Proposition~4.3]{FM87}; for a surjective homomorphism $f$ with kernel $\pi$, $[\theta,\psi]\vee\pi=f^{-1}[f(\theta\vee\pi),f(\psi\vee\pi)]$ \cite[Proposition~4.4(1)]{FM87}; and an algebra $A$ that is Abelian, meaning $[1_A,1_A]=0_A$, is affine \cite[Corollary~5.9]{FM87}: there is an Abelian group on its universe such that every term operation $g$ satisfies $g(x-y+z)=g(x)-g(y)+g(z)$ coordinatewise \cite[Definition~5.4]{FM87}.

\begin{lemma}\label{lem:affine}
Let $A$ be an Abelian algebra in the variety generated by $(D;\mm)$. Then $\mm(x,y,z)=x-y+z$ for an Abelian group on $A$. If moreover $\mm$ is conservative on $A$, then $|A|\le2$.
\end{lemma}

\begin{lemma}\label{lem:tops}
Let $M\subseteq D$ with $|M|\ge2$. The quotient $M/\eta_M$ is simple. If $M$ is big, $M/\eta_M$ is not Abelian. If $M$ is binary, then $\mm$ applied to a triple of elements of $M$ that meets both children returns the entry that is alone in its child.
\end{lemma}

\begin{lemma}[Rectangularity]\label{lem:rect}
Let $R\subseteq A\times B$ be closed with $\pr_1R=A$ and $\pr_2R=B$, where $A$, $B$ are closed sets. Then there are congruences $\alpha$ of $A$ and $\beta$ of $B$ and an isomorphism $\varphi\colon A/\alpha\to B/\beta$ with $R=\{(a,b):\varphi(a/\alpha)=b/\beta\}$.
\end{lemma}

\begin{lemma}[One coordinate]\label{lem:onecoord}
Let $R\subseteq A_1\times\dots\times A_n$, $n\ge1$, be a closed relation, and let $\theta$ be a congruence of $R$ such that $R/\theta$ is simple and not Abelian. Then the kernel of some projection $\pr_i$ is contained in $\theta$.
\end{lemma}

Lemmas~\ref{lem:affine}--\ref{lem:onecoord} are standard; their short proofs are in Appendix~\ref{app:proofs}.

\paragraph{The logic.} $\FPR_2$ is inflationary fixed-point logic with counting, with a second sort for the numbers $0,\dots,|G|$, extended by the operator of~\cite{DGHL09} that gives, as a number term, the rank over $\F_2$ of a matrix whose rows and columns are indexed by tuples of elements and whose entries are given by a formula; as usual, a number below $(|G|+1)^k$, such as the rank of a matrix indexed by $k$-tuples, is a $k$-tuple of numbers. We use the following standard facts. A greatest fixed point of a monotone first-order definable operator is definable. The number of classes, of each size, of a definable equivalence relation that satisfy a definable property is definable. A system of linear equations over $\F_2$ whose coefficient matrix and right-hand side are definable is solvable if and only if the matrix and the augmented matrix have the same rank; index sets consisting of tuples tagged by one of finitely many labels are encoded by tuples of elements when $|G|\ge2$, and the finitely many structures with one element are treated by a case distinction. Substituting formulas for relation symbols in a formula of $\FPR_2$ gives a formula of $\FPR_2$.

\section{Stable families}\label{sec:families}

\begin{lemma}\label{lem:step1}
The result of Step~1 does not depend on the order of the removals. It is a stable family that contains every stable family, and if the relations $R_C$ are closed, its lists, pairs and sets $T_C$ are closed. An instance with a solution passes the test.
\end{lemma}

The proofs of Lemmas~\ref{lem:step1}, \ref{lem:link} and~\ref{lem:comp} are in Appendix~\ref{app:proofs}. A family is \emph{closed} if its lists, pairs and sets $T_C$ are closed. In the rest of this section $F=(L,P)$ is a nonempty closed stable family for an instance whose relations $R_C$ are closed.

\begin{lemma}[Full or linked]\label{lem:link}
Let $u\ne v$. Either $P_{uv}=L_u\times L_v$, or $|L_u|,|L_v|\ge2$ and there is a bijection $\pi_{uv}$ from the children of $L_u$ to the children of $L_v$, induced by an isomorphism $L_u/\eta_{L_u}\to L_v/\eta_{L_v}$, such that every $(a,b)\in P_{uv}$ has $b$ in the image under $\pi_{uv}$ of the child of $a$. In the second case we call $u$ and $v$ \emph{linked}; then $L_u$ and $L_v$ are both big or both binary, and every child $c$ of $L_u$ contains some $a$ with a partner in $\pi_{uv}(c)$.
\end{lemma}

\begin{lemma}[Classes of linked variables]\label{lem:comp}
On the set of variables with big lists, the relation ``$u=v$ or $u$ and $v$ are linked'' is an equivalence relation, and $\pi_{uw}=\pi_{vw}\circ\pi_{uv}$ for distinct $u,v,w$ in one class.
\end{lemma}

The classes are called \emph{components}. For a component $K$ fix $v_K\in K$. A \emph{section} of $K$ is a child $s$ of $L_{v_K}$; we write $s(v)=\pi_{v_Kv}(s)$ for $v\in K$ and $s(v_K)=s$. If $C$ is a constraint and $I$ is the set of its positions with variable in $K$, then by~\eqref{eq:S} and Lemma~\ref{lem:comp} every $t\in T_C$ has $t_i\in s(v_i)$ for all $i\in I$, for one section $s$, the section of $t$.

\begin{lemma}[Factorization]\label{lem:fact}
Let $C$ be a constraint, $K_1,\dots,K_q$ the components that contain a variable of $C$, $I_l$ the set of positions of $C$ with variable in $K_l$, and $J_0$ the set of the other positions. Then
\[
T_C=\pr_{I_1}T_C\times\dots\times\pr_{I_q}T_C\times\pr_{J_0}T_C .
\]
\end{lemma}

The proof is in Appendix~\ref{app:proofs}. It applies Lemma~\ref{lem:onecoord} twice and uses that $\mm$ applied to three tuples in three different sections returns one of the three tuples.

\section{Proof of Theorem~\ref{thm:dec}}\label{sec:dec}

By Lemma~\ref{lem:step1} it remains to prove the following.

\begin{proposition}\label{prop:claim}
Let $F=(L,P)$ be a nonempty closed stable family, with an $\F_2$-solution, for an instance whose relations are closed. Then the instance has a solution $h$ with $h(v)\in L_v$ for every $v$.
\end{proposition}

\paragraph{Decoding at binary lists.} For an odd number $k$, a set $L\subseteq D$ and $\bar x\in L^k$, the \emph{parity descent} of $\bar x$ is the sequence $M_0=L,M_1,\dots$ in which, as long as $M_r$ is binary, $M_{r+1}$ is the child of $M_r$ that contains an odd number of the entries $x_i\in M_r$ (the number of entries in $M_r$ is odd by induction, so exactly one child qualifies). It ends in a set $N(\bar x)$ that is big or a leaf.

\begin{lemma}\label{lem:pd}
For every odd $k\ge1$ there is a term $T_k$ in the operation symbol of $\mm$ and $k$ variables such that for every $L\subseteq D$ and every $\bar x\in L^k$, the value of $T_k$ at $\bar x$ in $(D;\mm)$ lies in $N(\bar x)$.
\end{lemma}

The terms $T_k$ are constructed in Appendix~\ref{app:oddmax}: on chains with a suitable ternary operation they compute the largest value of odd multiplicity.

Fix an $\F_2$-solution $(X,Z,Y)$ of $F$. The \emph{weight} of a set $c\subseteq L_v$ is $X_v(c)=\sum_{a\in c}X_{v,a}$; so $X_v(L_v)=1$. The \emph{weight descent} of $v$ is the sequence $M_v^{(0)}=L_v,M_v^{(1)},\dots$ in which, as long as $M_v^{(r)}$ is binary, $M_v^{(r+1)}$ is its child of weight $1$. It ends at a set $N_v$, big or a leaf, at depth $r_v$. For $r\ge0$ let $F^{(r)}$ be the family with lists $L_v^{(r)}=M_v^{(\min(r,r_v))}$ and pairs $P_{uv}^{(r)}=P_{uv}\cap(L_u^{(r)}\times L_v^{(r)})$; then $T_C(F^{(r)})=T_C\cap\prod_iL^{(r)}_{v_i}$. Let $F^N=F^{(r)}$ for $r\ge\max_vr_v$, with lists $N_v$. So $F^{(r)}$ is $F$ after $r$ rounds of discarding, at every binary list, the child of weight $0$.

\begin{lemma}[Decoded tuple]\label{lem:decoded}
For a constraint $C$ let $t^1,\dots,t^{k}$ be the tuples $t\in T_C$ with $Y_{C,t}=1$ and let $d_C=T_k(t^1,\dots,t^k)$, computed coordinatewise. Then $d_C\in T_C(F^{(r)})$ for every $r$.
\end{lemma}

\begin{lemma}[Weights along linked pairs]\label{lem:transport}
Let $r\ge0$ and suppose $F^{(r')}$ is nonempty, closed and stable for every $r'\le r$. If $u\ne v$ are linked in $F^{(r)}$, then for every $r'\le r+1$: $\min(r',r_u)=\min(r',r_v)$, and every $(a,b)\in P_{uv}$ has $a\in L_u^{(r')}$ if and only if $b\in L_v^{(r')}$.
\end{lemma}

\begin{lemma}[Descent families are stable]\label{lem:stable}
For every $r\ge0$ the family $F^{(r)}$ is nonempty, closed and stable.
\end{lemma}

\begin{lemma}[Descent step]\label{lem:descent}
The family $F^N$ is nonempty, closed and stable, and it has an $\F_2$-solution.
\end{lemma}

\begin{lemma}[Section step]\label{lem:section}
Suppose $F$ has a component $K$. Then some section $s$ of $K$ has $X_{v_K}(s)=1$, and for each such $s$ the family $F^s$ with lists $s(v)$ for $v\in K$ and $L_v$ for $v\notin K$, and with pairs $P_{uv}\cap(L^s_u\times L^s_v)$, is nonempty, closed and stable and has an $\F_2$-solution.
\end{lemma}

The proofs of Lemmas~\ref{lem:decoded}, \ref{lem:transport}, \ref{lem:stable}, \ref{lem:descent} and~\ref{lem:section} are in Appendix~\ref{app:proofs}; Lemma~\ref{lem:transport} follows from the second family of equations. In Lemma~\ref{lem:stable} a tuple of a constraint is moved into the selected children by applying $\mm$ to it and two tuples whose labels are chosen so that the entries to be kept are alone in their children; the decoded tuple $d_C$ shows that the vector of selected children is a label vector of $T_C$. In Lemmas~\ref{lem:descent} and~\ref{lem:section} the $\F_2$-solution of the smaller family is a product of marginals of $Y_C$ over the factors of Lemma~\ref{lem:fact}.

\begin{proof}[Proof of Proposition~\ref{prop:claim}]
Induction on $\sum_v|L_v|$. If every list is a singleton $\{h(v)\}$, then $h$ is a solution, since each $T_C$ is nonempty and can only contain the tuple $(h(v_1),\dots,h(v_k))$. If some list is binary, $F^N$ has a smaller sum, satisfies the hypotheses by Lemma~\ref{lem:descent}, and a solution inside $F^N$ is a solution inside $F$. Otherwise some list is big, its variable lies in a component, and Lemma~\ref{lem:section} gives a family $F^s$ with a smaller sum that satisfies the hypotheses.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dec}]
An instance with a solution passes the test by Lemma~\ref{lem:step1}. If $G$ passes the test, the result of Step~1 is a nonempty closed stable family with an $\F_2$-solution (Lemma~\ref{lem:step1}; the relations of $H$ are closed), and Proposition~\ref{prop:claim} gives a solution. Definability is the case $k=0$ of Lemma~\ref{lem:param} below.
\end{proof}

\section{Counting}\label{sec:count}

\subsection{The product formula}

A \emph{relation} in this section is a nonempty closed set $R\subseteq D^U$ for a nonempty finite set $U$ of variables, with lists $L_v=\pr_vR$ and pairs $P_{uv}=\pr_{uv}R$. This family is nonempty, closed and stable for the instance on $U$ with the single constraint $R$, and $T_C=R$ for it; so the lemmas of Section~\ref{sec:families} apply. Let $U_b$ be the set of variables with binary lists and $B=\pr_{U_b}R$. Fix a linear order on $D$ and label by $0$ the child of a binary list that contains its least element, and by $1$ the other child. For $b\in B$ let $\lambda_v(b)\in\F_2$ be the label of the child of $L_v$ containing $b(v)$, and $\lambda=(\lambda_v)_{v\in U_b}$. By Lemma~\ref{lem:tops}, $\lambda(\mm(b,b',b''))=\lambda(b)+\lambda(b')+\lambda(b'')$, so $W=\lambda(B)$ is an affine subspace of $\F_2^{U_b}$. Each coordinate function $\lambda_v$ is not constant on $W$. Call $u,v\in U_b$ \emph{equivalent} if $\lambda_u+\lambda_v$ is constant on $W$; by Lemma~\ref{lem:link} this holds if and only if $u=v$ or $u,v$ are linked. For a class $P$ of this equivalence fix $v_P\in P$ and put $f_P=\lambda_{v_P}$ on $W$. For $w\in W$ let $B^w=\{b\in B:\lambda(b)=w\}$.

\begin{lemma}[Product over classes]\label{lem:binprod}
For every class $P$ and $\varepsilon\in\F_2$ the set $X_P^\varepsilon=\pr_PB^w$ is the same for all $w\in W$ with $f_P(w)=\varepsilon$, and for every $w\in W$
\[
B^w=\prod_PX_P^{f_P(w)} ,
\]
the product over all classes. Each $X_P^\varepsilon$ is a relation, and its list at $v\in P$ is a child of $L_v$.
\end{lemma}

The proof is in Appendix~\ref{app:proofs}: for $s$ with label vector $w$ and $u,u'$ with a common label vector $w'$, the tuple $\mm(s,u,u')$ has label vector $w$ and agrees with $s$ at every coordinate where $w$ and $w'$ differ.

\begin{theorem}[Product formula]\label{thm:count}
Let $R\subseteq D^U$ be a relation. With the notation above, with $K$ ranging over the components, $s$ over the sections of $K$, and $R_K^s$ the set of tuples of $\pr_KR$ in section $s$,
\[
|R|=\prod_K\Bigl(\sum_s|R_K^s|\Bigr)\cdot\sum_{w\in W}\prod_P\bigl|X_P^{f_P(w)}\bigr| .
\]
Every $R_K^s$ and $X_P^\varepsilon$ is a relation whose lists are children of the lists of $R$; so applying the formula repeatedly ends after at most $|D|-1$ rounds in relations with $|R|=1$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:fact} for the single constraint $R$, $R=\prod_K\pr_KR\times\pr_JR$ with $J$ the set of variables whose lists are binary or leaves. Every tuple of $\pr_KR$ lies in exactly one section, and each section occurs. The coordinates with leaf lists are constant, so $|\pr_JR|=|B|=\sum_{w\in W}|B^w|$, and Lemma~\ref{lem:binprod} applies. The set $R_K^s$ is closed and its list at $v$ is $s(v)$. The lists shrink strictly in each round, and a relation all of whose lists are leaves has one element.
\end{proof}

\subsection{Labels and the linear system}

An \emph{instance with lists} is $I=(G,\ell)$ with $\ell(v)\subseteq D$ for every element $v$ of $G$; $\Sol(I)$ is the set of homomorphisms $h$ from $G$ to $H$ with $h(v)\in\ell(v)$ for all $v$. It is the solution set of an instance whose relations are closed, namely the constraints of $G$ and a unary constraint $\ell(v)$ for every $v$; Lemma~\ref{lem:step1} and Proposition~\ref{prop:claim} apply to it, since they need only that the relations are closed. If $\Sol(I)\ne\emptyset$, the \emph{exact family} $F^*(I)$ has lists $\pr_v\Sol(I)$ and pairs $\pr_{uv}\Sol(I)$; it is nonempty, closed and stable for this instance.

\begin{lemma}[Label space]\label{lem:lab}
Let $\Sol(I)\ne\emptyset$, let $\cZ$ be the set of $\F_2$-solutions of $F^*(I)$, and for $v$ with binary exact list let $\ell_v(X,Z,Y)$ be the weight of the child labeled $1$. Then
\[
\{(\ell_v(z))_v:z\in\cZ\}=\{(\lambda_v(h))_v:h\in\Sol(I)\},
\]
where $v$ ranges over the variables with binary exact list.
\end{lemma}

The proof, in Appendix~\ref{app:proofs}, applies Lemma~\ref{lem:descent} and Proposition~\ref{prop:claim} to $F^*(I)$.

\begin{lemma}[Decision with definable lists]\label{lem:param}
Let $k\ge0$ and let $\lambda_a(\bar x,y)$, $a\in D$, be formulas of $\FPR_2$ with $|\bar x|=k$. There is a formula $\mathrm{sol}(\bar x)$ of $\FPR_2$ such that for every $G$ and $\bar g\in G^k$: $G\models\mathrm{sol}(\bar g)$ if and only if $\Sol(G,\ell_{\bar g})\ne\emptyset$, where $\ell_{\bar g}(v)=\{a:G\models\lambda_a(\bar g,v)\}$.
\end{lemma}
The proof is in Appendix~\ref{app:proofs}: Step~1 is a simultaneous fixed point and Step~2 a comparison of two ranks.

\subsection{Proof of Theorem~\ref{thm:main}}

Theorem~\ref{thm:count} expresses $|R|$ through the sizes of smaller relations, obtained by fixing the child of the list at one element; a spec records a sequence of such choices. A \emph{spec} of depth $j$ is a sequence $\sigma=((g_1,c_1),\dots,(g_j,c_j))$ of elements $g_i$ of $G$ and sets $c_i\subseteq D$. It defines an instance with lists $I_\sigma=(G,\ell_\sigma)$ and a set $U_\sigma$ of elements, as follows. For the empty spec, $\ell(v)=D$ for all $v$ and $U$ is the universe of $G$. Let $I_\sigma,U_\sigma$ be defined with $\Sol(I_\sigma)\ne\emptyset$, and let $R_\sigma=\pr_{U_\sigma}\Sol(I_\sigma)$, a relation with lists $L^\sigma_v$. The pair $(g,c)$ is \emph{admissible} for $\sigma$ if $g\in U_\sigma$, $|L^\sigma_g|\ge2$ and $c$ is a child of $L^\sigma_g$. Then $U_{\sigma(g,c)}$ is the set consisting of $g$ and the elements of $U_\sigma$ linked to $g$ in $R_\sigma$ (a component or a class of $R_\sigma$), and $\ell_{\sigma(g,c)}(u)=\pi_{gu}(c)$ for $u\in U_{\sigma(g,c)}$, with $\pi_{gg}(c)=c$, and $\ell_{\sigma(g,c)}(u)=\ell_\sigma(u)$ otherwise. A spec is admissible if each of its pairs is admissible for the preceding spec.

For an admissible spec, $R_{\sigma(g,c)}$ is the relation $(R_\sigma)_K^s$ of Theorem~\ref{thm:count} if $L^\sigma_g$ is big ($K$ the component of $g$, $s$ the section with $s(g)=c$), and the relation $X_P^\varepsilon$ if $L^\sigma_g$ is binary ($P$ the class of $g$, $\varepsilon$ the value of $f_P$ on the label vectors that put $g$ in $c$); in the second case this is Lemma~\ref{lem:binprod}. Hence admissible specs have depth at most $|D|-1$, and with $N(\sigma)=|R_\sigma|$ Theorem~\ref{thm:count} reads
\begin{equation}\label{eq:rec}
N(\sigma)=\prod_K\Bigl(\sum_cN(\sigma(g_K,c))\Bigr)\cdot\sum_{w\in W_\sigma}\prod_PN(\sigma(g_P,c_P(w))),
\end{equation}
where the first factor comes from the components (big lists) and the second from the classes of binary lists, $g_K$, $g_P$ are arbitrary members of the components and classes of $R_\sigma$, $c$ ranges over the children of $L^\sigma_{g_K}$, $W_\sigma$ is the label space of $R_\sigma$, and $c_P(w)$ is the child of $L^\sigma_{g_P}$ with label $w_{g_P}$. If $\Hom(G,H)>0$ then $N$ of the empty spec is $\Hom(G,H)$.

\emph{Definability of the data.} Fix the sets $c_1,\dots,c_j$. By induction on $j$ the following are definable in $\FPR_2$ with parameters $g_1,\dots,g_j$: admissibility of $\sigma$; membership in $U_\sigma$; the lists $\ell_\sigma$; the relations ``$a\in L^\sigma_v$'' and ``$(a,b)\in\pr_{uv}\Sol(I_\sigma)$''; linkage in $R_\sigma$ and the bijections $\pi_{uv}$. Indeed, given formulas for $\ell_\sigma$, Lemma~\ref{lem:param} with the list at one further parameter intersected with $\{a\}$, or the lists at two intersected with $\{a\}$ and $\{b\}$, defines the exact lists and pairs; whether a list has a given child is a property of the list, a subset of $D$; linkage is ``the pair relation is not full'', and $\pi_{uv}(c)$ is the child containing the partners of the elements of $c$; this defines admissibility, $U_{\sigma(g,c)}$ and $\ell_{\sigma(g,c)}$. Since the exact lists and pairs of $I_\sigma$ are definable, so are the sets $T_C(F^*(I_\sigma))$ and the system of Step~2 written with the exact family $F^*(I_\sigma)$, whose unknowns and equations are indexed by tuples of elements tagged by finitely many labels. Hence, by Lemma~\ref{lem:lab}, $W_\sigma$ is the image of the solution set $\cZ_\sigma$ of a definable system $Ax=\beta$ under the definable linear map $\Lambda=(\ell_v)_v$, $v$ ranging over the elements of $U_\sigma$ with binary list.

\emph{Residues.} By downward induction on the depth we define, for every choice of $c_1,\dots,c_j$ and every $r$, a formula expressing $N(\sigma)\equiv r\pmod p$ for admissible $\sigma$. At depth $|D|-1$ no pair is admissible and $N(\sigma)=1$. In general we evaluate~\eqref{eq:rec} modulo $p$. For a component $K$ the residue $a_K$ of $\sum_cN(\sigma(g,c))$ is a sum of at most $|D|$ residues and does not depend on $g\in K$. The product of the $a_K$ is $0$ if some $a_K$ is $0$, and otherwise, for $p=3$, it is $(-1)^{\nu}$ with $\nu$ the number of components with $a_K=2$, a definable number; for $p=2$ it is $1$. For an element $v$ with binary list and a child $c$ of its list let $n_v(c)$ be the residue of $N(\sigma(v,c))$; for linked $u,v$, $n_u(\pi_{vu}(c))=n_v(c)$. It remains to evaluate the sum over $W_\sigma$ in~\eqref{eq:rec}, which we call $\Sigma$.

If some $v$ has $n_v(c)=0$ for both children, $\Sigma\equiv0$. Otherwise let $A'x=\beta'$ be the system $Ax=\beta$ together with the equation ``the weight of $c$ at $v$ is $1$'' for every $v$ that has exactly one child $c$ with $n_v(c)\ne0$. Its solution set $\cZ'$ is mapped by $\Lambda$ onto the set $W'$ of all $w\in W_\sigma$ for which no factor of the product in~\eqref{eq:rec} vanishes, and $W'$ is an affine space or empty. The fibers of $\Lambda$ on $\cZ'$ have $2^{k}$ elements, where $k=n-\rk\binom{A'_0}{\Lambda}$, $n$ is the number of unknowns, $A'_0$ the coefficient matrix of $A'$, and $\binom{A'_0}{\Lambda}$ the matrix $A'_0$ extended by the rows of $\Lambda$.

\emph{Case $p=2$.} Every nonvanishing product is $1$, so $\Sigma\equiv|W'|$, which is odd if and only if $W'$ is a single point, that is, if and only if $A'x=\beta'$ is solvable and $\rk\binom{A'_0}{\Lambda}=\rk A'_0$.

\emph{Case $p=3$.} Let $\kappa\in\{1,-1\}$ be the product, over the classes $P$ for which $n_{g_P}$ takes only one nonzero value, of that value; it is determined by the parity of the number of such classes with value $2$. Let $E$ be the set of elements $v$ whose class has $\{n_v(c)\}=\{1,2\}$, let $c_v^-$ be the child of $v$ with value $2$, and let $e$ be $|E|$ minus the number of these classes (for fixed $x\in\cZ'$ the equations below of the elements of one class coincide, so they are one equation per class on as many unknowns as the class has elements). For $w\in W'$ let $\chi(w)$ be the number of these classes that $w$ puts into the child with value $2$. Then $\Sigma\equiv\kappa\sum_{w\in W'}(-1)^{\chi(w)}$ modulo $3$. Extend the system $A'x=\beta'$ by unknowns $y_v$, $v\in E$, and, for every $v\in E$, the equation
\[
\sum_{u\in E\text{ linked or equal to }v}y_u=\text{the weight of }c_v^-\text{ at }v .
\]
Let $\tilde\cZ$ be the solution set of the extended system. For $x\in\cZ'$ with $\Lambda(x)=w$ the right-hand sides are equal for all $v$ in one class, namely $1$ if $w$ puts the class into its child of value $2$ and $0$ otherwise; so $x$ has exactly $2^{e}$ extensions in $\tilde\cZ$, and on each of them $\sum_{v\in E}y_v=\chi(w)$ in $\F_2$. Therefore
\[
\sum_{(x,y)\in\tilde\cZ}(-1)^{\sum_vy_v}=2^{k+e}\sum_{w\in W'}(-1)^{\chi(w)} .
\]
The left-hand side is a sum of $(-1)^{\alpha}$ over an affine space for a linear functional $\alpha$: it is $0$ if the extended system is unsolvable or $\alpha$ is not in the row space of its coefficient matrix $\tilde A_0$, and otherwise it is $(-1)^{\alpha_0}2^{\tilde n-\rk\tilde A_0}$, where $\tilde n$ is the number of unknowns and $\alpha_0$ is the constant value of $\alpha$ on $\tilde\cZ$, which is $0$ if and only if the extended system with the equation $\alpha=0$ is solvable. Since $2\equiv-1$ and $2^{-1}\equiv-1$ modulo $3$, we get $\sum_{w\in W'}(-1)^{\chi(w)}\equiv(-1)^{k+e}(-1)^{\alpha_0}(-1)^{\tilde n-\rk\tilde A_0}$, so
\[
\Sigma\equiv\kappa\,(-1)^{\alpha_0+\tilde n-\rk\tilde A_0+k+e}\pmod 3
\]
in the second case and $\Sigma\equiv0$ in the first. All matrices are definable, so the ranks, the numbers $\tilde n$, $n$, $e$ and their parities are definable in $\FPR_2$.

This defines the residue of $N(\sigma)$ at every depth. The sentence $\psi_r$ says: $r=0$ and $\Sol(G)=\emptyset$ (Lemma~\ref{lem:param} with $k=0$), or $\Sol(G)\ne\emptyset$ and $N$ of the empty spec is congruent to $r$. This proves Theorem~\ref{thm:main}. \qed

\begin{corollary}
For every template $H$ with a conservative Mal'tsev polymorphism and $p\in\{2,3\}$, $\Hom(G,H)$ modulo $p$ is computable in polynomial time in $|G|$.
\end{corollary}

This follows from Theorem~\ref{thm:main}, since sentences of $\FPR_2$ are evaluated in polynomial time. For $p=3$ it is contained in Zheng's Theorem~2~\cite{Zhe26}; for $p=2$ we have not checked whether~\cite[Theorem~1.2]{BK25}, whose hypothesis is on a closure of $H$, covers it.

\section{Open questions}

\begin{question}
Is the residue of $\Hom(\cdot,H)$ modulo $5$ definable in $\FPR_2$ for every template $H$ with a conservative Mal'tsev polymorphism? By~\eqref{eq:rec} this reduces to sums $\sum_{w\in W}\prod_PN_P(f_P(w))$ modulo $5$ over definable affine spaces, which Zheng's Lemma~9~\cite{Zhe26} evaluates in polynomial time.
\end{question}

\begin{question}
Does the test of Definition~\ref{def:test} remain complete when the clause of rule~(c) about a third variable, or the unknowns $Z_{uv,ab}$, are omitted?
\end{question}

\appendix

\section{Terms for the largest value of odd multiplicity}\label{app:oddmax}

Fix a ternary operation symbol $f$. For a finite set $W$, a \emph{term over $W$} is a variable $x_i$, $i\in W$, or $f(t_1,t_2,t_3)$ for terms $t_1,t_2,t_3$ over $W$. In an algebra $(A;f)$ a term $t$ over $W$ defines an operation $A^W\to A$. Let $\ell_t\subseteq W$ be the set of variables with an odd number of occurrences in $t$; then $\ell_{f(t_1,t_2,t_3)}$ is the symmetric difference of the $\ell_{t_i}$, and $|\ell_t|$ is odd. For $J\subseteq W$, $t$ is \emph{odd at $J$} if $|J\cap\ell_t|$ is odd and \emph{even at $J$} otherwise. If $f(t_1,t_2,t_3)$ is even at $J$, then all three $t_i$ are even at $J$ or exactly one is. For $t$ even at $J$ the \emph{reduction} $t_J$ is the term over $W\setminus J$ defined by: $(x_i)_J=x_i$ (here $i\notin J$); if all $t_i$ are even at $J$, $f(t_1,t_2,t_3)_J=f((t_1)_J,(t_2)_J,(t_3)_J)$; if exactly one $t_i$ is even at $J$, $f(t_1,t_2,t_3)_J=(t_i)_J$. If no variable of $J$ occurs in $t$, in particular if $J=\emptyset$, then $t_J=t$.

Let $(A;f)$ be an algebra in which $f$ is a conservative minority operation. An element $\top\in A$ is a \emph{top} if $f(\top,b,c)=f(b,\top,c)=f(b,c,\top)=\top$ for all $b,c\in A\setminus\{\top\}$.

\begin{lemma}[Top reduction]\label{lem:top}
Let $\top$ be a top of $(A;f)$, $t$ a term over $W$, $x\in A^W$, $J=\{i:x_i=\top\}$ and $y=x|_{W\setminus J}$. If $t$ is odd at $J$, then $t(x)=\top$. If $t$ is even at $J$, then $t(x)=t_J(y)\ne\top$.
\end{lemma}
\begin{proof}
Induction on $t$. For $t=x_i$: $t$ is odd at $J$ if and only if $x_i=\top$, and otherwise $t(x)=x_i=t_J(y)$. In general $t_J(y)$ is an entry of $y$ since $f$ is conservative, so it is not $\top$. Let $t=f(t_1,t_2,t_3)$. By induction every $t_i$ odd at $J$ has value $\top$ and every $t_i$ even at $J$ has value $(t_i)_J(y)\ne\top$. If three or one of the $t_i$ are odd at $J$, then $t$ is odd at $J$ and $t(x)=\top$, by idempotence or by the definition of a top. If exactly two are odd, $t$ is even at $J$ and $t(x)$ is the value of the third, $(t_i)_J(y)=t_J(y)$, by the minority identities. If none is odd, $t(x)=f((t_1)_J(y),(t_2)_J(y),(t_3)_J(y))=t_J(y)$.
\end{proof}

For $n\ge1$ let $C_n$ be the algebra on $\{0,\dots,n-1\}$ in which $f(a,b,c)$ is the value occurring once if exactly two arguments are equal, the common value if all are equal, and the maximum if they are pairwise distinct. Here $f$ is a conservative minority operation, $C_n$ is a subalgebra of $C_{n+1}$, and $n-1$ is a top of $C_n$. For a finite set $W$ of odd size and $x\in C_n^W$ let $\OddMax_W(x)$ be the largest value with an odd number of occurrences in $x$. Let $\cO_W$ be the set of terms over $W$ that define $\OddMax_W$ on $C_n$ for every $n\ge1$.

\begin{lemma}\label{lem:Oprops}
Let $t\in\cO_W$. Then $\ell_t=W$, and for every $J\subseteq W$ of even size, $t$ is even at $J$ and $t_J\in\cO_{W\setminus J}$.
\end{lemma}
\begin{proof}
If $i\in W\setminus\ell_t$, let $x\in C_2^W$ have $x_i=1$ and all other entries $0$. Then $t$ is even at $\{i\}$, so $t(x)\ne1$ by Lemma~\ref{lem:top}, but $\OddMax_W(x)=1$. So $\ell_t=W$ and $t$ is even at every $J$ of even size. For $J=\emptyset$, $t_J=t$. For $J\ne\emptyset$ and $y\in C_n^{W\setminus J}$ let $x\in C_{n+1}^W$ extend $y$ by the value $n$ on $J$. By Lemma~\ref{lem:top}, $t_J(y)=t(x)=\OddMax_W(x)$, and this is $\OddMax_{W\setminus J}(y)$ because $n$ occurs an even number of times.
\end{proof}

Write $s\equiv s'$ if the terms $s,s'$ over the same set define the same operation on every $C_n$. For a set $L=\{l_1,\dots,l_{2r+1}\}$ of odd size let $c_L$ be the term $x_{l_1}$ if $r=0$ and $f(x_{l_1},x_{l_2},c_{L\setminus\{l_1,l_2\}})$ otherwise; then $\ell_{c_L}=L$.

\begin{lemma}[Realization]\label{lem:real}
Let $W$ be a finite set, $\ell\subseteq W$ of odd size, $\cK$ a set of nonempty subsets $J\subseteq W$ with $|J\cap\ell|$ even, and $s_J$ a term over $W\setminus J$ for each $J\in\cK$. Then there is a term $t$ over $W$ with $\ell_t=\ell$ and $t_J\equiv s_J$ for every $J\in\cK$.
\end{lemma}
\begin{proof}
Induction on $|\cK|$, for all $\ell$ and all families $(s_J)$ at once. If $\cK=\emptyset$, take $t=c_\ell$. If $\cK=\{J\}$, let $s=s_J$, read as a term over $W$; no variable of $J$ occurs in it. The set $\delta=\ell\,\triangle\,\ell_s$ has even size. Pick $j\in J$ and put $t=f(s,x_j,c_{\delta\triangle\{j\}})$. Then $\ell_t=\ell$; at $J$, $s$ is even, $x_j$ is odd, and $c_{\delta\triangle\{j\}}$ is odd because $|J\cap\delta|$ is even; so $t_J$ is the reduction of $s$ at $J$, which is $s$.

Let $|\cK|\ge2$. Choose distinct $J_1,J_2\in\cK$ and $q\in J_1\triangle J_2$, and let $\cK_1=\{J\in\cK:q\in J\}$ and $\cK_0=\cK\setminus\cK_1$; both are nonempty. By induction there is $t^1$ with $\ell_{t^1}=\ell$ and $(t^1)_J\equiv s_J$ for $J\in\cK_1$. Every $J\in\cK_0$ is nonempty and has $|J\cap\{q\}|=0$, and $(t^1)_J$ is defined; so by induction, applied twice with the odd set $\{q\}$ and the family $\cK_0$, there are terms $Y,Z$ with $\ell_Y=\ell_Z=\{q\}$, $Y_J\equiv(t^1)_J$ and $Z_J\equiv s_J$ for $J\in\cK_0$. Put $t=f(t^1,Y,Z)$; then $\ell_t=\ell$. For $J\in\cK_1$, $Y$ and $Z$ are odd at $J$ and $t^1$ is even, so $t_J=(t^1)_J\equiv s_J$. For $J\in\cK_0$ all three are even, and $t_J=f((t^1)_J,Y_J,Z_J)\equiv f((t^1)_J,(t^1)_J,s_J)\equiv s_J$ by the minority identity.
\end{proof}

\begin{theorem}\label{thm:oddmax}
For every finite set $W$ of odd size, $\cO_W$ is nonempty.
\end{theorem}
\begin{proof}
Induction on $|W|$. If $W=\{i\}$, take $x_i$. Otherwise let $\cK$ be the set of nonempty subsets of $W$ of even size and choose $s_J\in\cO_{W\setminus J}$ for $J\in\cK$ by induction. Lemma~\ref{lem:real} with $\ell=W$ gives $t$ with $\ell_t=W$ and $t_J\equiv s_J$. Let $x\in C_n^W$, $M$ its largest entry and $J=\{i:x_i=M\}$; $M$ is a top of the subalgebra $C_{M+1}$, which contains all entries. If $|J|$ is odd, $t$ is odd at $J$ and $t(x)=M=\OddMax_W(x)$ by Lemma~\ref{lem:top}. If $|J|$ is even, $t(x)=t_J(x|_{W\setminus J})=\OddMax_{W\setminus J}(x|_{W\setminus J})=\OddMax_W(x)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pd}]
Let $T_k\in\cO_{\{1,\dots,k\}}$, read with $f=\mm$. Let $\bar x\in L^k$ with parity descent $M_0,M_1,\dots$, and let $W_r=\{i:x_i\in M_r\}$, a set of odd size. We show by induction on $r$ that there is $t_r\in\cO_{W_r}$ with $T_k(\bar x)=t_r(\bar x|_{W_r})$; for $r=0$ take $t_0=T_k$. Let $M_r$ be binary with children $E$ and $O$, where $E$ contains an even number of the entries indexed by $W_r$, and let $J=\{i\in W_r:x_i\in E\}$, so $W_{r+1}=W_r\setminus J$. The relation $\theta$ on $M_r$ whose classes are $E$ and the singletons of $O$ is a congruence: for $a,b\in E$ and $y,z\in M_r$, the values $\mm(a,y,z)$ and $\mm(b,y,z)$ both lie in $E$ if $y,z\in E$ or $y=z$ or $y,z$ are distinct elements of $O$ (in the last case they are $a$ and $b$ by Lemma~\ref{lem:tops}), and both equal the one of $y,z$ that lies in $O$ if exactly one does; the same holds in the other argument positions. In the quotient $M_r/\theta$ the operation $\mm$ is a conservative minority operation and the class $E$ is a top, by Lemma~\ref{lem:tops}. By Lemma~\ref{lem:Oprops}, $t_r$ is even at $J$ and $t_{r+1}=(t_r)_J\in\cO_{W_{r+1}}$. By Lemma~\ref{lem:top} in $M_r/\theta$, the elements $t_r(\bar x|_{W_r})$ and $t_{r+1}(\bar x|_{W_{r+1}})$ of $M_r$ have the same $\theta$-class, and the second lies in $O$ because $\mm$ is conservative; the $\theta$-classes of elements of $O$ are singletons, so the two elements are equal. At the end of the descent, $T_k(\bar x)=t_r(\bar x|_{W_r})\in M_r=N(\bar x)$ because $\mm$ is conservative.
\end{proof}

\section{Proofs of lemmas of Sections~\ref{sec:prelim} to~\ref{sec:count}}\label{app:proofs}

\paragraph{Proof map.} Lemma~\ref{lem:fact} (factorization at big lists) is used in Lemmas~\ref{lem:stable}, \ref{lem:descent}, \ref{lem:section} and in Theorem~\ref{thm:count}. Lemma~\ref{lem:pd} (decoding at binary lists) gives Lemma~\ref{lem:decoded}. Lemma~\ref{lem:move}, used in Lemma~\ref{lem:descent}, uses Lemmas~\ref{lem:fact}, \ref{lem:transport} and~\ref{lem:stable}. Lemmas~\ref{lem:descent} and~\ref{lem:section} are the two induction steps of Proposition~\ref{prop:claim}, which gives Theorem~\ref{thm:dec}. Lemma~\ref{lem:binprod} and Lemma~\ref{lem:fact} give Theorem~\ref{thm:count}; Lemma~\ref{lem:lab} uses Lemma~\ref{lem:descent} and Proposition~\ref{prop:claim}; Theorem~\ref{thm:count}, Lemma~\ref{lem:lab} and Lemma~\ref{lem:param} give Theorem~\ref{thm:main}.

\begin{proof}[Proof of Lemma~\ref{lem:affine}]
Take the group given by affineness and call one element $0$. As $\mm(0,0,0)=0$, the map $\mm\colon A^3\to A$ is a group homomorphism, so $\mm(x,y,z)=\mm(x,0,0)+\mm(0,y,0)+\mm(0,0,z)=x+\mm(0,y,0)+z$, and $0=\mm(y,y,0)=y+\mm(0,y,0)$. If $\mm$ is conservative, then $2a-b\in\{a,b\}$ for all $a,b$, hence $2(a-b)=0$. For pairwise distinct $a,b,c$ the value $a-b+c$ is not $a$ and not $c$, and $a-b+c=b$ gives $a-c=2(b-c)=0$; so $A$ has no three distinct elements.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tops}]
The quotient is simple because $\eta_M$ is maximal, and $\mm$ is conservative on it. A big $M$ has a quotient with at least three elements, which is not Abelian by Lemma~\ref{lem:affine}. If $M$ is binary, $\mm$ is the minority operation on the two-element quotient, so the value lies in the child of the entry that is alone in its child, and it is one of the three entries.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:rect}]
If $(a,b),(a,b'),(a',b)\in R$ then $\mm((a',b),(a,b),(a,b'))=(a',b')\in R$. So the relation ``$a$ and $a'$ have a common partner'' is an equivalence $\alpha$ on $A$ whose classes have equal sets of partners, and it is closed, hence a congruence; likewise $\beta$ on $B$. The sets of partners of the $\alpha$-classes are the $\beta$-classes, which gives the bijection $\varphi$; it is a homomorphism because $R$ is closed.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:onecoord}]
For $n=1$ the kernel is the equality relation. Let $n\ge2$, let $\alpha$ be the kernel of $\pr_1$ and $\beta$ the kernel of the projection to the other coordinates; $\alpha\wedge\beta=0$. If neither is contained in $\theta$, then $\alpha\vee\theta=\beta\vee\theta=1$ since $\theta$ is a maximal congruence ($R/\theta$ is simple), and $[1,1]=[\alpha\vee\theta,\beta\vee\theta]\le[\alpha,\beta]\vee\theta\le(\alpha\wedge\beta)\vee\theta=\theta$. By the homomorphism property the quotient $R/\theta$ is then Abelian, a contradiction. If $\alpha\le\theta$ we are done; if $\beta\le\theta$, apply induction to the projection of $R$ to the coordinates $2,\dots,n$ and the congruence $\theta/\beta$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:step1}]
The result is stable by definition. Let $S$ be a stable family. By induction over the run, $S$ is contained in the current family $F$, and then $T_C(S)\subseteq T_C(F)$: a removal that would delete an item of $S$ is refuted by the support that the item has in $S$. So the result is the largest stable family, independently of the order.

Let $(L,P)$ be the result. The lists are closed because $\mm$ is conservative. Let $P'_{uv}$ be the closure of $P_{uv}$ under $\mm$; then $P'_{uv}\subseteq L_u\times L_v$ and $F'=(L,P')$ is a family containing $(L,P)$. We show that $F'$ is stable. Removals (a) and (b) do not apply because $T_C(F')\supseteq T_C(L,P)$ and $P'\supseteq P$. For (c) we show by induction on the generation of $(a,b)\in P'_{uv}$ that it has all supports in $F'$. Pairs of $P_{uv}$ have them. If $(a,b)=\mm((a_1,b_1),(a_2,b_2),(a_3,b_3))$ and $t^k\in T_C(F')$ has $(t^k_i,t^k_j)=(a_k,b_k)$, then $t=\mm(t^1,t^2,t^3)$ lies in $R_C$, respects repeated variables, has entries in the lists and pairs in $P'$, so $t\in T_C(F')$ and $(t_i,t_j)=(a,b)$; if $(a_k,c_k)\in P'_{uw}$ and $(c_k,b_k)\in P'_{wv}$ then $c=\mm(c_1,c_2,c_3)$ has $(a,c)\in P'_{uw}$ and $(c,b)\in P'_{wv}$. Hence $F'$ is stable, so $F'\subseteq(L,P)$ and $P'=P$. Finally $T_C$ is closed, since $\mm$ of three of its tuples lies in $R_C$, respects repeated variables and has entries in the lists and pairs in the closed relations $P$.

If $h$ is a solution, the family with $L_v=\{h(v)\}$ and $P_{uv}=\{(h(u),h(v))\}$ is stable and nonempty, so the instance passes Step~1, and putting the unknowns indexed by $(v,h(v))$, $(uv,h(u)h(v))$ and $(C,(h(v_1),\dots,h(v_k)))$ equal to $1$ and all others equal to $0$ solves the system.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:link}]
Here and in the next proof $F=(L,P)$ is a nonempty closed stable family as in Section~\ref{sec:families}. By~\eqref{eq:S} and stability, $P_{uv}$ is closed with projections $L_u$ and $L_v$. Take $\alpha,\beta,\varphi$ from Lemma~\ref{lem:rect}. If $\alpha$ is the full relation, so is $\beta$, and $P_{uv}$ is full. Otherwise both are proper, so $\alpha\le\eta_{L_u}$ and $\beta\le\eta_{L_v}$, and $\varphi$ maps the unique maximal congruence $\eta_{L_u}/\alpha$ of $L_u/\alpha$ to $\eta_{L_v}/\beta$. This induces the isomorphism of the quotients by $\eta$, and the statements follow.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:comp}]
Let $u,v$ and $v,w$ be linked, $u\ne w$. Every $(a,b)\in P_{uw}$ has a $c$ with $(a,c)\in P_{uv}$ and $(c,b)\in P_{vw}$, so $b$ lies in $\pi_{vw}(\pi_{uv}(\text{child of }a))$. As $L_u$ has at least three children, $P_{uw}$ is not full, so $u,w$ are linked, and $\pi_{uw}$ is determined by the pairs.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fact}]
First let $K$ be one component, $I$ the set of positions of $C$ with variable in $K$, $J$ the set of the other positions, $P_I=\pr_IT_C$ and $P_J=\pr_JT_C$. We show $T_C=P_I\times P_J$. This is trivial if $I$ or $J$ is empty. By Lemma~\ref{lem:rect} there are congruences $\theta_I$ of $P_I$, $\theta_J$ of $P_J$ and an isomorphism $P_I/\theta_I\to P_J/\theta_J$ describing $T_C$. Let $S=L_{v_K}/\eta$ and let $\sigma\colon P_I\to S$ send a tuple to its section; $\sigma$ is a surjective homomorphism (it is a projection followed by a quotient map and a bijection $\pi$), and $S$ is simple and not Abelian by Lemma~\ref{lem:tops}. So $\ker\sigma$ is a maximal congruence of $P_I$.

\emph{Case $\theta_I\subseteq\ker\sigma$.} Then $\sigma$ factors through $P_I/\theta_I\cong P_J/\theta_J$: there is a surjective homomorphism $\sigma'\colon P_J\to S$ with $\sigma(x)=\sigma'(y)$ for all $(x,y)\in T_C$. By Lemma~\ref{lem:onecoord} applied to $P_J\subseteq\prod_{j\in J}L_{v_j}$ and $\ker\sigma'$, there are $j\in J$ and a surjective homomorphism $\varphi\colon L_{v_j}\to S$ with $\sigma'(y)=\varphi(y_j)$. The kernel of $\varphi$ is a maximal congruence, so it is $\eta_{L_{v_j}}$, and $L_{v_j}$ is big. For $i\in I$ we have $v_i\ne v_j$, and every $(a,b)\in P_{v_iv_j}=\pr_{ij}T_C$ satisfies $\varphi(b)=$ the section of the child of $a$; so $P_{v_iv_j}$ is not full, $v_i$ and $v_j$ are linked, and $v_j\in K$, contradicting $j\in J$.

\emph{Case $\theta_I\not\subseteq\ker\sigma$.} Then $\theta_I\vee\ker\sigma=1$, and as congruences permute, every fiber $F_s=\sigma^{-1}(s)$ meets every $\theta_I$-class. Suppose $\theta_I\ne1$ and let $\psi\supseteq\theta_I$ be a maximal congruence of $P_I$ with quotient map $\rho\colon P_I\to Q=P_I/\psi$; every $F_s$ is mapped onto $Q$. If $Q$ is not Abelian, Lemma~\ref{lem:onecoord} applied to $P_I\subseteq\prod_{i\in I}L_{v_i}$ gives $i\in I$ such that $\psi$ contains the kernel of $\pr_i$; then $\psi$ is the preimage of a maximal congruence of $L_{v_i}$, that is, of $\eta_{L_{v_i}}$, so $\psi=\ker\sigma\supseteq\theta_I$, a contradiction. So $Q$ is Abelian, and by Lemma~\ref{lem:affine} $\mm(x,y,z)=x-y+z$ on $Q$ for an Abelian group. Take three distinct sections $s_1,s_2,s_3$ and let $j$ be the index with $\mm(s_1,s_2,s_3)=s_j$ in $S$. For $e_k\in F_{s_k}$ and $i\in I$, the entries $e_1(i),e_2(i),e_3(i)$ lie in three distinct children of $L_{v_i}$ and $\mm(e_1(i),e_2(i),e_3(i))$ lies in the child $s_j(v_i)$ and is one of the three entries, so it is $e_j(i)$. Hence $\mm(e_1,e_2,e_3)=e_j$ and $\rho(e_j)=\rho(e_1)-\rho(e_2)+\rho(e_3)$ for all $e_k\in F_{s_k}$. If $j=1$ this gives $\rho(e_2)=\rho(e_3)$, so $\rho$ is constant on $F_{s_2}$; if $j=3$, $\rho$ is constant on $F_{s_2}$ likewise; if $j=2$, varying $e_1$ with $e_2,e_3$ fixed shows that $\rho$ is constant on $F_{s_1}$. In each case $|Q|=1$, a contradiction. So $\theta_I=1$ and $T_C=P_I\times P_J$.

For several components: if $T_C=\pr_{I_1}T_C\times\pr_{J_1}T_C$ with $J_1$ the complement of $I_1$, and $T_C=\pr_{I_2}T_C\times\pr_{J_2}T_C$ likewise, then for $y\in\pr_{I_2}T_C$ and $z\in\pr_{J_1\setminus I_2}T_C$ choose $t\in T_C$ extending $z$; the tuple that equals $y$ on $I_2$ and $t$ elsewhere is in $T_C$. So $\pr_{J_1}T_C=\pr_{I_2}T_C\times\pr_{J_1\setminus I_2}T_C$, and the claim follows by iteration.
\end{proof}

In the following proofs $F$, $(X,Z,Y)$, $F^{(r)}$, $N_v$, $r_v$ and $d_C$ are as in Section~\ref{sec:dec}. A variable $v$ is \emph{descending at stage $r$} if $r<r_v$; otherwise its list in $F^{(r)}$ is $N_v$, which is big or a leaf.

\begin{proof}[Proof of Lemma~\ref{lem:decoded}]
The number $k$ is odd since $\sum_tY_{C,t}=1$, and $d_C\in T_C$ because $T_C$ is closed. At position $i$ the number of $t^j$ with $t^j_i=a$ is congruent to $X_{v_i,a}$ modulo $2$, by the fourth family of equations. Hence the parity descent of the column $(t^1_i,\dots,t^k_i)$ in $L_{v_i}$ is the weight descent of $v_i$, and $d_C(i)\in N_{v_i}$ by Lemma~\ref{lem:pd}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:transport}]
Induction on $r'$; the case $r'=0$ is trivial. Let $r'\le r$ and assume the claim for $r'$. The relation $P^{(r')}_{uv}$ is not full, since otherwise $P^{(r)}_{uv}$ would be full. By Lemma~\ref{lem:link} in $F^{(r')}$ the lists $L_u^{(r')}$ and $L_v^{(r')}$ are both binary or both not. If they are not binary, both descents have ended and nothing changes at $r'+1$. If they are binary, let $\pi$ be the bijection of their children. For a child $c$ of $L_u^{(r')}$, the claim for $r'$ shows that all partners in $P_{uv}$ of elements of $c$ lie in $L_v^{(r')}$, hence in $\pi(c)$, and symmetrically; so by the second family of equations
\[
X_u(c)=\sum_{(a,b)\in P_{uv}\cap(c\times\pi(c))}Z_{uv,ab}=X_v(\pi(c)).
\]
So $\pi$ maps the child of weight $1$ to the child of weight $1$, which gives the claim for $r'+1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:stable}]
$F^{(r)}$ is closed: its lists are subsets of $D$, and its pairs and tuple sets are intersections of closed sets. We prove by induction on $r$ that $F^{(r)}$ is stable and nonempty; $F^{(0)}=F$. Assume the claim for all stages up to $r$. Then Lemma~\ref{lem:transport} is available for pairs linked in $F^{(r)}$.

Fix a constraint $C$. By Lemma~\ref{lem:fact} in $F^{(r)}$, $T_C(F^{(r)})=\prod_KA_K\times B$, where $K$ ranges over the components of $F^{(r)}$ meeting $C$ and $B$ is the projection to the set $J_0$ of the other positions; the positions in $J_0$ have variables that are descending at stage $r$ or whose list is a leaf. For $b\in B$ and a descending position $i$ let $\mu_i(b)\in\F_2$ be $0$ if $b(i)$ lies in the child $M^{(r+1)}_{v_i}$ of weight $1$ and $1$ otherwise. By Lemma~\ref{lem:tops}, $\mu=(\mu_i)_i$ satisfies $\mu(\mm(b,b',b''))=\mu(b)+\mu(b')+\mu(b'')$, so $\mu(B)$ is an affine subspace; it contains $0$, because the restriction of $d_C$ to $J_0$ lies in $B$ and $d_C(i)\in N_{v_i}$ (Lemma~\ref{lem:decoded}). So $\mu(B)$ is a linear subspace.

\emph{Moving a tuple.} Let $b\in B$ and let $U$ be a set of descending positions such that some $p'\in\mu(B)$ has $p'_i=1$ for all $i\in U$. Choose $b',b''\in B$ with $\mu(b')=p'$ and $\mu(b'')=p'+\mu(b)$ and let $b^*=\mm(b,b',b'')$. Then $\mu(b^*)=0$, and $b^*(i)=b(i)$ for every $i\in U$ with $\mu_i(b)=0$, since there $b'(i)$ and $b''(i)$ lie in the other child (Lemma~\ref{lem:tops}). For every $t\in T_C(F^{(r)})$ with $t|_{J_0}=b$, the tuple that equals $t$ outside $J_0$ and $b^*$ on $J_0$ lies in $T_C(F^{(r+1)})$. Likewise the tuple that equals $t$ outside $J_0$ and $d_C$ on $J_0$ lies in $T_C(F^{(r+1)})$; we call it the tuple obtained by \emph{resetting} $t$.

\emph{Rule (a).} Let $a\in L^{(r+1)}_{v_i}$ and $t\in T_C(F^{(r)})$ with $t_i=a$. If $i\notin J_0$, reset $t$. If $v_i$ has a leaf list, $d_C$ has $d_C(i)=a$. If $v_i$ is descending, then $\mu_i(t|_{J_0})=0$, and $\mu_i$ is not constant on $B$ because $\pr_iB=L^{(r)}_{v_i}$; move $t|_{J_0}$ with $U=\{i\}$.

\emph{Rule (b).} Let $a\in L_u^{(r+1)}$ and $v\ne u$. If $P^{(r)}_{uv}$ is full, every $b\in L_v^{(r+1)}$ is a partner. Otherwise take a partner $b\in L_v^{(r)}$ of $a$ in $F^{(r)}$; by Lemma~\ref{lem:transport}, $b\in L_v^{(r+1)}$.

\emph{Rule (c), constraints.} Let $(a,b)\in P^{(r+1)}_{uv}$, $(v_i,v_j)=(u,v)$, and $t\in T_C(F^{(r)})$ with $(t_i,t_j)=(a,b)$. If neither $u$ nor $v$ is descending, reset $t$; entries at leaf positions do not change. If exactly one is descending, say $u$, move $t|_{J_0}$ with $U=\{i\}$; the entry at $j$ is outside $J_0$ or at a leaf position. If both are descending, the projection of $\mu(B)$ to the coordinates $i,j$ is a linear subspace of $\F_2^2$ on which neither coordinate vanishes identically, so it contains $(1,1)$; move $t|_{J_0}$ with $U=\{i,j\}$.

\emph{Rule (c), third variable.} Let $(a,b)\in P^{(r+1)}_{uv}$ and $w\notin\{u,v\}$, and take $c\in L_w^{(r)}$ with $(a,c)\in P_{uw}$, $(c,b)\in P_{wv}$. If $w$ is not descending, $c\in L_w^{(r+1)}$. If $w$ is descending and $u,w$ are linked in $F^{(r)}$, or $w,v$ are, then $c\in L_w^{(r+1)}$ by Lemma~\ref{lem:transport}. Otherwise both relations are full in $F^{(r)}$ and every $c\in L_w^{(r+1)}$ works.

So $F^{(r+1)}$ is stable. Its lists are nonempty, its sets $T_C$ contain $d_C$, and its pairs are nonempty by rule (b).
\end{proof}

\begin{lemma}\label{lem:move}
Let $K$ be a component of $F^N$, $C$ a constraint and $I\ne\emptyset$ the set of its positions with variable in $K$. If $t\in T_C$ has $t_i\in N_{v_i}$ for one $i\in I$, then it has this for all $i\in I$, and $t|_I\in\pr_IT_C(F^N)$.
\end{lemma}
\begin{proof}
Let $R$ be the largest $r_v$. All pairs of distinct variables of $K$ are linked in $F^N=F^{(R)}$, so by Lemmas~\ref{lem:stable} and~\ref{lem:transport} all $v\in K$ have the same depth $r_K$, the first statement holds, and all pairs in $K$ are linked in every $F^{(r)}$. We construct $t^{(r)}\in T_C(F^{(r)})$ with $t^{(r)}|_I=t|_I$ for $r\le r_K$, starting with $t^{(0)}=t$. Let $r<r_K$. In the notation of the proof of Lemma~\ref{lem:stable}, the positions in $I$ are descending and, being linked with child bijections that preserve weight, have equal coordinates $\mu_i$ on $B$, which are not identically $0$. Moving $t^{(r)}|_{J_0}$ with $U=I$ keeps the entries on $I$ and gives $t^{(r+1)}$. At stage $r_K$ the lists of $K$ are the big sets $N_v$, pairwise linked, and a variable with big list linked to one of them at this stage is linked to it in $F^N$, since neither list changes later; so $K$ is a component of $F^{(r_K)}$. By Lemma~\ref{lem:fact} the tuple that equals $t^{(r_K)}$ on $I$ and $d_C$ elsewhere lies in $T_C(F^{(r_K)})$; all its entries lie in the sets $N_v$, so it lies in $T_C(F^N)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:descent}]
The first part is Lemma~\ref{lem:stable}. The lists of $F^N$ are big or leaves, so by Lemmas~\ref{lem:link} and~\ref{lem:fact}, $P^N_{uv}$ is full unless $u,v$ lie in one component, and $T_C(F^N)=\prod_KA_K\times\{e_C\}$, where $K$ ranges over the components of $F^N$ meeting $C$, $A_K=\pr_{I_K}T_C(F^N)$, and $e_C$ is the tuple of leaves at the other positions. Define $X^N_{v,a}=X_{v,a}$ for $a\in N_v$; $Z^N_{uv,ab}=Z_{uv,ab}$ if $u,v$ are in one component and $Z^N_{uv,ab}=X_{u,a}X_{v,b}$ otherwise; and $Y^N_{C,t}=\prod_KY^K(t|_{I_K})$ with
\[
Y^K(x)=\sum_{t\in T_C:\ t|_{I_K}=x}Y_{C,t}\qquad(x\in A_K).
\]
The equations of Step~2 for $F^N$ hold. $X_v(N_v)=1$ by the definition of the descent. For $u,v$ in one component and $a\in N_u$, all partners of $a$ in $P_{uv}$ lie in $N_v$ (Lemma~\ref{lem:transport}), so $\sum_bZ^N_{uv,ab}=X_{u,a}$; in the other case the sum is $X_{u,a}X_v(N_v)=X_{u,a}$. By Lemma~\ref{lem:move}, for $i\in I_K$ and $a\in N_{v_i}$ every $t\in T_C$ with $t_i=a$ has $t|_{I_K}\in A_K$; hence $\sum_{x\in A_K}Y^K(x)=X_{v_i}(N_{v_i})=1$, $\sum_{x:x_i=a}Y^K(x)=X_{v_i,a}$, and $\sum_{x:(x_i,x_j)=(a,b)}Y^K(x)=Z_{v_iv_j,ab}$ for $i,j\in I_K$ with $v_i\ne v_j$. As each factor has total $1$, the third, fourth and fifth families of equations for $Y^N$ follow by multiplying; at a leaf position the right-hand side is $X_v(N_v)=1$, and for positions in different factors the right-hand side is a product.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:section}]
For linked $u,v\in K$ and a child $c$ of $L_u$, the second family of equations gives $X_u(c)=X_v(\pi_{uv}(c))$, as in the proof of Lemma~\ref{lem:transport}. So $X_v(s(v))$ does not depend on $v\in K$, and since the weights of the sections sum to $1$, some section has weight $1$. Fix such an $s$.

$F^s$ is closed. Variables $u\in K$, $v\notin K$ are not linked, so $P_{uv}$ is full (Lemma~\ref{lem:link}). For a constraint $C$ with positions $I$ in $K$ and $J$ outside, $T_C=A\times B$ by Lemma~\ref{lem:fact}, and $T_C(F^s)=A^s\times B$ with $A^s$ the set of tuples of $A$ in section $s$; if $I=\emptyset$ then $T_C(F^s)=T_C$. Rule (a): for $i\in I$ and $a\in s(v_i)$ a tuple of $T_C$ with $t_i=a$ has its $I$-part in section $s$; for $j\in J$ replace the $I$-part of a supporting tuple by an element of $A^s$, which is nonempty. Rule (b): partners inside $K$ lie in the corresponding child; all other pairs with an end in $K$ are full. Rule (c): supporting tuples are treated as in rule (a). For a third variable $w\notin K$ the witness of $F$ is a witness in $F^s$. If $w\in K$ and one of $u,v$ lies in $K$, the witness of $F$ lies in $s(w)$; if $w\in K$ and $u,v\notin K$, both relations are full and every element of $s(w)$ is a witness. So $F^s$ is stable and nonempty.

Define $X^s$ by restriction; $Z^s_{uv,ab}=Z_{uv,ab}$ if $u,v\in K$ or $u,v\notin K$, and $Z^s_{uv,ab}=X_{u,a}X_{v,b}$ if exactly one of $u,v$ is in $K$; $Y^s_C=Y_C$ if $I=\emptyset$, and otherwise $Y^s_{C,(x,y)}=Y^I(x)Y^J(y)$ with $Y^I(x)=\sum_{t:t|_I=x}Y_{C,t}$ for $x\in A^s$ and $Y^J(y)=\sum_{t:t|_J=y}Y_{C,t}$ for $y\in B$. The total of $Y^I$ over $A^s$ is $X_{v_i}(s(v_i))=1$ for any $i\in I$, and the total of $Y^J$ is $1$; the marginals of $Y^I$ at positions and pairs of positions in $I$ are the restrictions of $X$ and $Z$, since a tuple with one entry in section $s$ has its whole $I$-part in section $s$. The equations follow as in the proof of Lemma~\ref{lem:descent}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:binprod}]
The linear parts of the functions $f_P$ on the direction space $W_0$ of $W$ are nonzero and pairwise distinct, so for classes $P\ne Q$ there is $d\in W_0$ with $f_P(w+d)=f_P(w)$ and $f_Q(w+d)\ne f_Q(w)$ for all $w$. We say that $Q$ \emph{flips} along $d$.

\emph{Swap rule.} If $s\in B^w$ and $u,u'\in B^{w+d}$ with $d\in W_0$, then $\mm(s,u,u')\in B^w$, and it agrees with $s$ on every class that flips along $d$, since there $s$ is alone in its child (Lemma~\ref{lem:tops}).

\emph{One bit.} Let $f_P(w)=f_P(w')$ and $t\in B^{w'}$. Choose $p'\in W$ with $f_P(p')\ne f_P(w')$ and put $p''=p'+w'+w\in W$; then $f_P(p'')=f_P(p')$. For $b'\in B^{p'}$ and $b''\in B^{p''}$ the tuple $\mm(t,b',b'')$ lies in $B^w$ and agrees with $t$ on $P$. So $\pr_PB^{w'}\subseteq\pr_PB^w$, and equality holds by symmetry.

\emph{Product.} We show by induction on $|\cS|$ that $\pr_{\bigcup\cS}B^w=\prod_{P\in\cS}\pr_PB^w$ for every set $\cS$ of classes and every $w\in W$. Let $|\cS|\ge2$, $P\in\cS$, $Q\in\cS\setminus\{P\}$, and $d$ as above. Let $\cS_0$ consist of the classes of $\cS\setminus\{P\}$ that do not flip along $d$; then $|\cS_0\cup\{P\}|<|\cS|$. Let $s,t\in B^w$ and $y\in\pr_{\bigcup\cS_0}B^{w+d}$. By induction at $w+d$ and by the one-bit statement, $(t|_P,y)$ and $(s|_P,y)$ lie in $\pr_{P\cup\bigcup\cS_0}B^{w+d}$; choose $u,u'\in B^{w+d}$ extending them. Then $r=\mm(s,u,u')\in B^w$ equals $\mm(s,t,s)=t$ on $P$, equals $\mm(s,y,y)=s$ on $\bigcup\cS_0$, and equals $s$ on the classes of $\cS$ that flip. So $\pr_{\bigcup\cS}B^w=\pr_PB^w\times\pr_{\bigcup(\cS\setminus\{P\})}B^w$, and induction finishes.

The set $B^w$ is closed and nonempty, so $X_P^\varepsilon$ is a relation. Every $a\in L_v$, $v\in P$, occurs in some $b\in B$, so the lists of $X_P^0$ and $X_P^1$ at $v$ are the two children of $L_v$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:lab}]
The indicator vector of $h\in\Sol(I)$ is an $\F_2$-solution with $\ell_v=\lambda_v(h)$. Conversely let $z\in\cZ$. By Lemma~\ref{lem:descent} the family $F^*(I)^N$ built from $z$ satisfies the hypotheses of Proposition~\ref{prop:claim}, which gives $h\in\Sol(I)$ with $h(v)\in N_v$ for all $v$. If the exact list of $v$ is binary, $N_v$ is contained in its child of weight $1$, so $\lambda_v(h)=\ell_v(z)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:param}]
By Lemma~\ref{lem:step1} and Proposition~\ref{prop:claim} for the instance with lists, $\Sol(G,\ell)\ne\emptyset$ if and only if the instance passes the test. The removed items of Step~1 are pairs $(v,a)$ and quadruples $(u,v,a,b)$ with $a,b$ from the fixed set $D$, so they form finitely many relations on $G$ of arity at most $2$; the removal rules are first-order in these relations, the relations of $G$ and the formulas $\lambda_a$ (a tuple $t\in T_C$ is one of finitely many tuples of a relation of $H$), and they are monotone. So the final lists, pairs and sets $T_C$ are definable by a simultaneous inflationary fixed point. The unknowns and equations of Step~2 are indexed by tuples of elements tagged by finitely many labels, and each coefficient is given by a first-order formula in the final relations. Solvability is a comparison of two ranks.
\end{proof}

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved the theorems, and Claude Fable 5.2 wrote this text from those proofs and searched the literature. Separate Claude instances (Claude Opus 5.5 and Claude Sonnet 5.5) re-derived the proofs, tested the statements by computation and read the text for clarity and scope, and an OpenAI model, through the Codex command-line tool, checked an earlier version of the proof of the decision theorem (Theorem~\ref{thm:dec}) and then this whole note, including the counting proofs; the repairs found are applied. Google's Gemini read this version; none of its points changed the text. These checks are not peer review.

\end{document}